\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,float}
\usepackage[hidelinks,bookmarksopen=true]{hyperref}

\usepackage{orcidlink}
\hypersetup{pdftitle={Phase shifts of integer tetration in squarefree radices},pdfauthor={Marco Ripà and Aldo Roberto Pessolano},pdfsubject={Phase shifts, exact period spectrum, and decimal classification}}

\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\tower}[1]{{{}^{#1}a}}
\newcommand{\start}{\bar b(a)}
\newcommand{\speed}{v^{[r]}_{\bar b}(a)}
\newcommand{\speedd}{v_{\bar b}(a)}
\newcommand{\shift}[1]{s^{[r]}_{#1}(a)}
\newcommand{\sfirst}{s_{\bar b}(a)}
\newcommand{\doi}[1]{\href{https://doi.org/10.7546/nntdm.#1}{10.7546/nntdm.#1}}
\begin{document}
\setlength\abovedisplayskip{7pt}
\setlength\belowdisplayskip{7pt}
\title{Phase shifts of integer tetration in squarefree radices}
\author{Marco Ripà\,\orcidlink{0000-0002-6036-5541} \and Aldo Roberto Pessolano\,\orcidlink{0009-0005-6539-2249}}
\date{}
\maketitle

\begin{abstract}
\noindent We investigate the periodic behavior of the phase shifts of integer tetration in squarefree radices. For every squarefree radix $r>1$ and every integer tetration base $a>1$ such that $r\nmid a$, we establish a multiplicative recurrence for the phase shifts starting from the least hyperexponent $\bar{b}(a)$ at which the congruence speed becomes constant. We prove that periodicity begins no later than height $\bar{b}(a)+1$ and that this bound is sharp. The spectrum of least eventual periods is precisely the set of positive divisors of Carmichael's function $\lambda(r)$. Moreover, the realization of each divisor of $\lambda(r)$ by infinitely many tetration bases extends to arbitrary integer radices $r>1$. We also recover a multiplicative lower bound for the constant congruence speed in composite squarefree radices. In the decimal numeral system, we establish the exact classification of the ordered asymptotic phase shift cycles according to the parity of the tetration base: all $21$ previously conjectured cycles occur for odd bases, whereas precisely the $14$ conjectured cycles occur for even bases not divisible by $5$.
\end{abstract}

\section{Introduction and notation}
The first author initiated the study of the congruence speed of integer tetration and the associated phase shifts in his 2011 monograph \cite{book} (see also \cite{speed2020,graham}): the aim of the present work is to develop the phase-shift theory in squarefree numeral systems, following the notation introduced in \cite{notation}.

Let $a>1$ be an integer, the \emph{tetration base}, and let $r\ge2$ be an integer, the \emph{radix}. Define $\tower{0}:=1$, $\tower{b+1}:=a^{\tower{b}}$ and $D_b:=\tower{b}-\tower{b+1}$ for integers $b\ge0$. For $b\ge1$, let
\[
 S_b:=\max\{j\in\mathbb Z_{\ge0}:r^j\mid D_b\}.
\]
Thus, $S_b$ denotes the number of matching trailing digits of $\tower{b}$ and $\tower{b+1}$ in radix-$r$, allowing leading zeros where necessary. We adopt the convention $S_0:=0$ as in \cite{speed}; in particular, this initial value need not equal the largest exponent $j$ such that $r^j\mid D_0$. For every integer $b\ge1$, we define the \emph{phase shift} $\shift{b}\in\{1,\ldots,r-1\}$ and the \emph{congruence speed}, respectively, by
\[
 \shift{b}\equiv\frac{D_b}{r^{S_b}}\pmod{r},\qquad v_b^{[r]}(a):=S_b-S_{b-1}.
\]
Counting digit positions from zero on the right, the phase shift is the difference between the digits of $\tower{b}$ and $\tower{b+1}$ at position $S_b$, reduced to its least positive residue modulo $r$ (e.g., $4$ and $4^4=256$ already differ in the units place, giving $4-6\equiv8\pmod{10}$).

Following the notation of Ripà and Di Pietro (see \cite[Definitions~2.1--2.2 and Appendix B]{notation}), write $\start$ for the least positive hyperexponent from which the \emph{congruence speed} $v_b^{[r]}(a)$ is constant, whenever such a hyperexponent exists. Write $\speed$ for that constant, where the subscript $\bar b$ is evaluated at $a$. The radix is fixed in each discussion, so we suppress its dependence in $\bar{b}(a)$ and omit $[r]$ in decimal.

In the decimal numeral system, the first author defined the \emph{asymptotic phase shift} (APS) of $a$ in \cite[Definition~3.2]{graham} by the ordered array of phase shifts at heights $\bar{b}(a),\ldots,\bar{b}(a)+3$, reduced to the shortest corresponding cyclic word. Theorem 5 establishes that this word repeats with its least period at every height $b\ge\bar{b}(a)$.

We denote an ordered word by concatenating its digits (e.g., $6248$ represents $[6,2,4,8]$).

\para{Dependence on the starting height.} For $a=4$, the two sequences begin
\[
  (S_1,S_2,\ldots)=(0,1,2,3,\ldots),\qquad
  (s_1(4),s_2(4),\ldots)=(8,\underbrace{6,2,4,8}_{\text{one cycle}},6,2,4,8,\ldots).
\]
The phase shifts are periodic from height $1$, but the congruence speed becomes constant at height $2$. Thus, the APS of $4$ is $6248$ (rather than its rotation $8624$). The distinction is relevant to the classification of the APS cycles of even tetration bases.

\para{Ripà's conjecture (2024).} In the first author's 2024 preprint (subsequently published as \cite{graham}), he conjectured that, for $10\nmid a$, the APS belongs to the set of $21$ ordered words listed in Table~\ref{tab:words}, and that, for even $a$, it belongs to the subset of $14$ words therein (see \cite[Appendix]{graham}). NOELOO6 \cite{noel} and Singh \cite{singh,corr} subsequently proved the general inclusion in the set of $21$ words. We establish the exact classification of the ordered cycles according to the parity of $a$, including the restriction to $14$ cycles for even $a$, and prove periodicity from $\bar{b}(a)$ for every admissible decimal tetration base. Sections 2--4 develop the underlying law and period spectrum for squarefree radices, and Sections 5--6 establish the decimal classification.

\para{The convention at height zero.} For $a=301$, the counts begin $4,6,8$ and the shifts $1,3,9,7,1$. In the notation of \cite{notation} the profiles are $\mathcal V(301)=(4\,;2)$ and $\Delta(301)=(1\,;[3,9,7,1])$. Thus, $\bar b(301)=2$ and the word is $3971$ (see \cite[p.~612]{graham}). A literal application at height $1$ of the congruence-speed definitions in \cite[Definition~2.2]{graham} and \cite[Definition~2.1]{notation}, with $\tower{0}=1$, would instead give $S_0=2$, $\bar b(301)=1$ and $1397$ (see also \cite{singh}). Our convention $S_0=0$ follows \cite{speed} and is consistent with the previously published example $\operatorname{APS}(301)=[3,9,7,1]$ in \cite{graham}.

\section{Local valuations and leading units}
The position of the least significant non-stable digit is determined by the number of matching digits of consecutive tetrations. Its phase shift can be recovered by retaining both the valuation and the leading unit of their difference at each prime dividing the radix.

Let $r$ be squarefree. For every prime $p\mid r$ and every nonzero integer $x$, define its leading unit $u_p(x)\in\Fp^\times$ by
\[
 u_p(x)\equiv\frac{x}{p^{\nu_p(x)}}\pmod{p},
\]
where $\nu_p(x)$ denotes the $p$-adic valuation of $x$. Here and below, the local calculation starts with the actual value $D_0=1-a$, even when $p\mid a-1$. Since $r$ is squarefree, for every integer $b\ge1$ we have $S_b=\min_{p\mid r}\nu_p(D_b)$. Dividing $D_b$ by $r^{S_b}$ yields the following congruence in each field $\Fp$:
\begin{equation}\label{crt}
 \shift{b}\equiv
 \begin{cases}
 0\pmod{p} & \text{if }\nu_p(D_b)>S_b\\
 u_p(D_b)(r/p)^{-S_b}\pmod{p} & \text{if }\nu_p(D_b)=S_b
 \end{cases}.
\end{equation}
Only primes attaining the minimum contribute. The Chinese remainder theorem then determines the shift. The following form of lifting the exponent tracks both quantities in one step.

\para{Lemma 1 (lifting with the leading unit).} Let $m\ge1$, $x>1$ and $p\mid x-1$, with $4\mid x-1$ if $p=2$. Then
\[
 \nu_p(x^m-1)=\nu_p(x-1)+\nu_p(m),\qquad
 u_p(x^m-1)=u_p(x-1)u_p(m).
\]
\begin{proof}
For $x=1+p^k u$, $p\nmid u$, the binomial theorem gives $x^p\equiv1+p^{k+1}u\pmod{p^{k+2}}$ under these hypotheses. Write $m=p^j n$ with $p\nmid n$. Apply this step $j$ times. Raising the result to the power $n$ preserves the valuation of the difference from $1$ and multiplies its leading unit by $n$.
\end{proof}
Since $D_b=\tower b(1-a^{-D_{b-1}})$, a prime $p\mid a$ gives
\[
 \nu_p(D_b)=\nu_p(a)\cdot\tower{b-1},\qquad
 u_p(D_b)=u_p(a)^{\tower{b-1}}.
\]
For odd $p\nmid a$, let $c_p(a):=\nu_p(a^{p-1}-1)=\nu_p(a^{\ord_p(a)}-1)$, where the notation $c_p(a)$ for the local valuation increment agrees with \cite[Lemma~3.2]{nonconstant}. Define $\gamma_p(a):=u_p(a^{\ord_p(a)}-1)/\ord_p(a)$ in $\Fp$. If $\ord_p(a)\nmid D_{b-1}$, then $p\nmid D_b$. Otherwise, Lemma 1 with $x=a^{\ord_p(a)}$ and $m=-D_{b-1}/\ord_p(a)$ gives
\begin{equation}\label{lift}
 \nu_p(D_b)=\nu_p(D_{b-1})+c_p(a),\qquad
 u_p(D_b)=\tower b\,\gamma_p(a)\,u_p(D_{b-1})\quad\text{in }\Fp .
\end{equation}
The two signs in $1-x^m$ and $m$ cancel.

For $p=2$ and odd $a$, take $c_2(a):=\nu_2(a^2-1)-1$ and $\gamma_2(a):=1$. Here $D_{b-1}$ is even, including at $b=1$. Apply Lemma 1 to $a^2\equiv1\pmod{8}$ with exponent $-D_{b-1}/2$ to obtain \eqref{lift} at every step.

\para{Eventual constant speed.} The towers stabilize modulo every positive integer $n$ by induction from $n=1$. For $p^j\mid n$ they eventually vanish modulo $p^j$ if $p\mid a$. Otherwise, the exponent stabilizes modulo $\varphi(p^j)<n$. Combine the prime powers. In particular, $\ord_p(a)\mid D_{b-1}$ eventually for each odd $p\nmid a$ above. Thus, for $r\nmid a$ the minimum eventually follows the line of least slope and then least intercept, since the valuations for $p\mid a$ outgrow every line. Consequently, for each squarefree $r>1$ and each $a>1$ such that $r\nmid a$,
\begin{equation}\label{eq:speed-squarefree}
 \speed=\min_{p\mid r,\,p\nmid a}c_p(a)>0.
\end{equation}
This is consistent with \cite[Appendix B, Remark 5]{notation}; the same local growth argument also underlies the congruence-speed results of \cite{nonconstant}.

\para{Corollary (multiplicative lower bound).} Let $r>1$ be a composite squarefree integer, and let $a>1$ satisfy $r\nmid a$. With $a=\prod_{i=1}^{\omega(a)}p_i^{\eta_i}$ denoting the canonical prime factorization of $a$, we have
\begin{equation}\label{eq:multiplicative-bound}
 v_{\bar b}^{[r]}(a)\ge\min_{1\le i\le\omega(a)}v_{\bar b}^{[r]}(p_i).
\end{equation}
\begin{proof}
For each prime $p\mid r$ with $p\nmid a$, none of the primes $p_i$ equals $p$. If $p$ is odd, the congruences $p_i^{p-1}\equiv1\pmod{p^{\min_i c_p(p_i)}}$ for all $i$ imply $a^{p-1}\equiv1\pmod{p^{\min_i c_p(p_i)}}$. For $p=2$, use $p_i^2\equiv1\pmod{2^{1+\min_i c_2(p_i)}}$ to obtain $a^2\equiv1\pmod{2^{1+\min_i c_2(p_i)}}$. Therefore, in either case,
\[
 c_p(a)\ge\min_{1\le i\le\omega(a)}c_p(p_i)\ge\min_{1\le i\le\omega(a)}v_{\bar b}^{[r]}(p_i),
\]
where the second inequality follows from \eqref{eq:speed-squarefree}, since $r$ is composite and hence does not divide any $p_i$. Taking the minimum over the primes $p\mid r$ such that $p\nmid a$ and using \eqref{eq:speed-squarefree} again proves \eqref{eq:multiplicative-bound}.
\end{proof}
This proves the inequality in the last line of Equation~(3.4) of Conjecture~3.1 in \cite{notation}. On 6 December 2026, Camdon Ogle sent the first author a proof of this inequality using the same local valuation argument, together with a Lean 4.19.0 formalization; then, on 8 December 2026, he provided an unpublished manuscript \cite{ogle}, disclosing the use of AI tools to develop the proof and its formalization. We include the above deduction from \eqref{eq:speed-squarefree} for completeness.

\para{The leading error and the next digit.} Assume $r\nmid a$ and $b\ge\start$. Write $T_\infty$ for the stable residues, with component $\xi_p\in\mathbb Z_p$. For $j\ge b$, $S_{j+1}>S_j>0$, so $p\mid D_{j+1}$ and \eqref{lift} or the formula for $p\mid a$ gives strict local growth. Thus, $\tower b-\xi_p=\sum_{j\ge b}D_j$ has the valuation and leading unit of $D_b$. The digit at position $S_b$ of $\tower{b+1}$ is already permanent, giving
\begin{equation}\label{prediction}
 T_\infty\equiv \tower b-r^{S_b}\shift b\pmod{r^{S_b+1}}.
\end{equation}
For example, when $a=4$ and $b=2$, the tetration is $256$, $S_2=1$, and $s_2(4)=6$. Subtracting $6$ from the tens digit $5$ gives $9$ modulo $10$. Thus, every tetration of base $4$ from height $3$ onward ends in $96$ (see also the example $a=3$ in \cite[Sec.~3]{graham}).

\section{Multiplicative recurrence in squarefree radices}
From the least hyperexponent of constant congruence speed, a Chinese remainder component of the phase shift that is nonzero at a prime dividing the tetration base vanishes at the following height. Every surviving component obeys a fixed multiplicative recurrence (see Theorem 2 below).

\textbf{Theorem 2.} Let $r$ be squarefree and $r\nmid a$. As in Section 1, the subscript $\bar b$ refers to $\start$. Define the multiplier $M$ modulo $r$ by its components $M_p\in\Fp$ for each prime $p\mid r$:
\[
 M_p:=\begin{cases}
 \tower{\bar b(a)}\,\gamma_p(a)\,(r/p)^{-\speed} & \text{if }p\nmid a\text{ and }\nu_p(D_{\bar b})=S_{\bar b}\\
 0 & \text{otherwise}
 \end{cases}.
\]
Then, $M\not\equiv0\pmod{r}$ and, for every integer $j\ge0$,
\begin{equation}\label{main}
 \shift{\bar b+j}\equiv\shift{\bar b}M^j\pmod{r}.
\end{equation}
The least eventual period is $L:=\lcm_{p\mid r,\,M_p\ne0}\ord_p(M_p)$. The shifts are periodic from $\start$ if and only if no prime dividing both $a$ and $r$ attains the minimum $S_{\bar b}$. In that case periodicity may begin earlier. Otherwise, it begins exactly at $\start+1$.

\begin{proof}
Since $S_{\bar b}=S_{\bar b-1}+\speed\ge\speed>0$, all towers from $\start$ agree modulo $r$. For $p\mid r$ with $p\nmid a$, \eqref{lift} holds even on the step \emph{into} $\start$, since $p\mid D_{\bar b}$. If $\nu_p(D_{\bar b})=S_{\bar b}$, then
\[
 c_p(a)=\nu_p(D_{\bar b})-\nu_p(D_{\bar b-1})
 \le S_{\bar b}-S_{\bar b-1}=\speed\le c_p(a) .
\]
This uses only $S_0\le\nu_p(D_0)$ when $\start=1$. Equality forces the prime to stay at the minimum. Any such prime initially above it remains above it, since its slope is at least $\speed$.

For $p\mid a$, the valuation at least doubles at every step because $a^t\ge2t$ for positive integers $t$. After $j\ge2$ steps it exceeds $S_{\bar b}+j\speed$. Equality after one step would require $\nu_p(D_{\bar b})=S_{\bar b}=\speed$ and $\tower{\bar b(a)}=2\cdot\tower{\bar b(a)-1}$. This forces $a=2$ and $\start=1$ or $2$. But $r\nmid2$ gives $S_1=0$, and $D_2=-12$ gives $S_2\le1<\nu_2(D_2)$ since $r$ has an odd prime factor.

Thus, the minimum at $\start+1$ must be attained by a prime that already attained it at $\start$ and does not divide $a$. Hence, $M\not\equiv0\pmod{r}$. For each prime $p\mid r$ such that $M_p\ne0$, \eqref{lift} multiplies the leading unit by $\tower{\bar b(a)}\gamma_p(a)$ at each step, while \eqref{crt} contributes the factor $(r/p)^{-\speed}$. All other components vanish after the first step. This proves \eqref{main}, with $M^0=1$. Each surviving component starts nonzero and has period $\ord_p(M_p)$. A component lost at the first step never returns, proving both assertions.
\end{proof}
\para{Constant speed one step before periodicity.} For $r=15$, $a=5$, we have $\nu_3(D_b)=b$, $\nu_5(D_b)=\tower{b-1}$ for $b\ge1$. So $\bar b(5)=1$. $\gamma_3(5)=1$ and both leading units at $b=1$ are $1$. By \eqref{crt}, the initial shift is $2$ modulo both primes. Since $M_3=1$ and $M_5=0$, the next shift is $2$ modulo $3$ and $0$ modulo $5$, hence $5$ modulo $15$. The shifts are $2,5,5,\ldots$. By \eqref{prediction},
\[
 T_\infty\equiv5-15\cdot2\equiv200=13\cdot15+5\pmod{225}.
\]
The digit in position $1$ settles at $13$.

\para{Periodicity before constant speed.} For $r=6$, $a=2$, $\nu_2(D_b)=\tower{b-1}$ and $\nu_3(D_b)=b-1$ for $b\ge1$. Hence, $\bar b(2)=2$, yet the first two shifts are both $4$ and $M_3=1$, so every shift is $4$.
\para{Digit frequencies.} A repeat after $j>0$ steps on the cycle forces $M_p^j=1$ for every prime $p\mid r$ such that $M_p\ne0$, so $L\mid j$. Its $L$ digits are distinct. At any positive block length the $L$ cyclic blocks thus have distinct first digits and frequency $1/L$ each. The block entropy is $\log_2 L$ bits for every length, so the entropy rate is zero.

\section{Spectrum of least eventual periods}
Carmichael's $\lambda(r)$ is the least positive exponent that sends every unit modulo $r$ to $1$. To prescribe a period, we choose the tetration base so that the multiplier has the desired order. This works even for radices with repeated prime factors.

\textbf{Theorem 3.} For every $r\ge2$, each positive divisor of Carmichael's function $\lambda(r)$ occurs as the least eventual period of the shifts for infinitely many tetration bases $a$, even with $\start=\speed=2$. For squarefree $r$ and $r\nmid a$ these are all the possibilities. In particular, the maximum least eventual period is $\lambda(r)=\lcm_{p\mid r}(p-1)$. If $r$ is squarefree and $r\mid a$, the phase shift is eventually constant (see the last paragraph of this section), so including these bases does not enlarge the spectrum.

\begin{proof}
For squarefree $r$, each order in Theorem 2 divides $p-1$. The Chinese remainder theorem and cyclicity of $\Fp^\times$ give the stated formula for the exponent $\lambda(r)$ of $(\mathbb Z/r\mathbb Z)^\times$.

For the converse take any $r\ge2$ and $a=1+r^tu$ with $t\ge2$, $u>0$ and $\gcd(u,r)=1$. For $m>0$ with $r^j\mid m$, $j\ge0$, we have
\[
 a^m-1\equiv m r^t u\pmod{r^{j+t+1}}.
\]
Indeed, for $p^e\parallel r$ the $k$th binomial term, $2\le k\le m$, has valuation at least $ej-\nu_p(k)+etk$ by $k\binom{m}{k}=m\binom{m-1}{k-1}$. This is at least $e(j+t+1)$ since $e(t(k-1)-1)\ge 2k-3\ge k-1\ge\nu_p(k)$. Start with $D_0=-r^tu$. Apply the congruence with $m=-D_{b-1}$, $j=bt$ to $D_b=\tower b(1-a^m)$. Since $\tower b\equiv1\pmod{r}$, induction gives
\[
 S_b=(b+1)t,\qquad \shift b\equiv-u^{b+1}\pmod{r}\qquad (b\ge1).
\]
The speeds begin $2t,t,t,\ldots$, so $\start=2$ and $\speed=t$. The least period is $\ord_r(u)$. Some unit has order $\lambda(r)$: multiply one element of maximal prime-power order for each prime dividing the exponent. Powers of that unit realize every divisor. Set $t=2$ and add multiples of $r$ to $u$.
\end{proof}

\para{Recognizing constant speed.} For squarefree $r$ with $r\nmid a$, Section 2 gives the final speed directly from $a$. At any $b\ge1$ one can test whether the speed has stabilized:
\begin{equation}\label{test}
 \start\le b\quad\Longleftrightarrow\quad v_b^{[r]}(a)=\speed
 \quad\text{and}\quad a\,\shift b\not\equiv0\pmod{r}.
\end{equation}
The product need only be nonzero. By \eqref{crt}, this detects a prime at the minimum that does not divide $a$. Theorem 2 gives necessity. Conversely, $S_b\ge\speed>0$ and the inequality in the proof of Theorem 2, applied at $b$, forces the selected prime to have slope $\speed$.

For all $j\ge0$ we have $D_j\mid D_{j+1}$. Indeed, $a-1\mid a^{a-1}-1$, and the induction follows from $\tower j\mid\tower{j+1}$ and $a^m-1\mid a^n-1$ when $m\mid n$. Thus, every $p\mid r$ divides all differences from $D_b$ onward. For $p\nmid a$, \eqref{lift} gives a gain of at least $\speed$, with equality at the selected prime. For $p\mid a$, the valuation at least doubles, gaining at least $S_b\ge\speed$. The minimum therefore gains exactly $\speed$ at every step.

For $r=6$, $a=22$, $\nu_2(D_b)=\tower{b-1}$ and $\nu_3(D_b)=b+1$ for $b\ge1$. The counts begin $1,3,4,5$, so the speeds begin $1,2,1,1$. The first speed already equals the final one, yet $\bar b(22)=3$. Indeed, $22s_1^{[6]}(22)=22\cdot3\equiv0\pmod{6}$.

\para{When $r\mid a$.} For squarefree $r$ let $e:=\max\{j:r^j\mid a\}$ and $u:=a/r^e$. Then, $S_b=e\cdot\tower{b-1}$ and $\shift b\equiv u^{\tower{b-1}}\pmod{r}$. Some prime of $r$ does not divide $u$, so this residue is nonzero. The speed diverges, while the shift becomes constant by stabilization of the exponent modulo $p-1$ at each prime $p\mid r$ with $p\nmid u$.

\section{Decimal classification for even tetration bases}
\textbf{Proposition 4.} For even $a>1$ with $5\nmid a$, the decimal APS ranges over exactly the $14$ words with an even witness in Table~\ref{tab:words}. Each occurs on an infinite arithmetic progression of even bases.

\para{The sixteen candidate cycles.} The geometric description in \cite{noel,singh} allows four initial even digits $2,4,6,8$ and four nonzero ratios modulo $5$. Each residue in $\mathbb F_5^\times$ determines one of these digits (e.g., the ratio $2$ gives the orbit $6\to2\to4\to8\to6$). The initial digit at $\start$ is subject to a further restriction for even tetration bases (see \cite[p.~12]{singh}, where this restriction was left open).

\begin{proof}
By \eqref{eq:speed-squarefree}, $\speedd=\nu_5(a^4-1)$. In both cases considered below, we will show that $5$ alone attains the minimum at $\start$ and that $\tower{\bar b(a)}\equiv1\pmod{5}$. Thus, $M_5=\gamma_5(a)\,2^{-\speedd}$ and $M_2=0$ in Theorem 2. The shifts from $\start$ are consequently even with ratio $M_5$ modulo $5$. Dividing the first shift by $M_5$ moves one step backwards around the orbit. To exclude the digit $4$ as the predecessor for a four-cycle, it suffices to show that
\[
 \sfirst/M_5\ne4\qquad\text{in }\mathbb F_5.
\]
To find the initial digit, we first determine $\start$. Since $4\mid\tower{b-1}$ for $b\ge3$, we have $\tower b\equiv1\pmod{5}$ at those heights.

\emph{Case 1.} Suppose $a\not\equiv1\pmod{5}$. Then, $\ord_5(a)\in\{2,4\}$, $\ord_5(a)\nmid a-1$ and $\nu_5(D_1)=0$. Let $k:=2$ if $\ord_5(a)\mid a$ and $k:=3$ otherwise. This is the first positive height with $5\mid D_k$, since $D_1\equiv a\pmod{4}$ and $4\mid D_b$ for $b\ge2$. Hence, $\nu_5(D_b)=(b-k+1)\speedd$ for $b\ge k$.

Now $\speedd<a$, since $5^{\speedd}\le a^4-1<5^a$ for $a\ge2$ (check $2,3$ and use $(1+1/a)^4<5$ for $a\ge3$). Thus, $\nu_2(D_k)\ge a>\speedd$ and this valuation at least doubles at each step. It follows that $S_b=\nu_5(D_b)<\nu_2(D_b)$ from $k$ onward. The preceding speeds are zero, so $\start=k$.

We have $\tower k\equiv1\pmod{5}$ also when $k=2$, since then $\ord_5(a)\mid a$. Using $\nu_5(D_{k-1})=0$ in \eqref{crt} and \eqref{lift} gives
\[
 \sfirst/M_5\equiv D_{k-1}\equiv\tower{k-1}-1\pmod{5}.
\]
For $k=2$, the least nonnegative residue of $a-1$ modulo $5$ belongs to $\{1,2,3\}$. For $k=3$, we have $\ord_5(a)=4$, $a\equiv2\pmod{4}$, so $\tower2\equiv-1\pmod{5}$ and the residue is $3$.

\emph{Case 2.} Suppose $a\equiv1\pmod{5}$. Here $\nu_5(D_b)=(b+1)\speedd$ and $\nu_2(D_2)\ge a\ge5^{\speedd}+1>3\speedd$. Again $5$ alone attains the minimum from height $2$. Since $S_1=\min\{\nu_2(a),2\speedd\}$, we have $\start=2$ if $S_1=2\speedd$ and $\start=3$ otherwise. Since $\tower{\bar b(a)}\equiv1\pmod{5}$, iterating \eqref{lift} from $u_5(D_0)=-\gamma_5(a)$ gives $\sfirst\equiv-M_5^{\start+1}\pmod{5}$.

In both cases, Theorem 2 now gives even shifts with ratio $M_5$. A four-cycle requires $M_5\in\{2,3\}$, so $M_5^2=-1$ in $\mathbb F_5$. In Case 2, the predecessor $-M_5^{\start}$ is therefore $1$ or $M_5$ in $\mathbb F_5$. Together with Case 1, this rules out the words $8624$ and $2684$, since their predecessors are $8/2=4$ and $2/3=4$ in $\mathbb F_5$, respectively. Table~\ref{tab:words} realizes the remaining fourteen.
\par\emph{Two starting points.} Both $a=4$ and $a=72$ give $\start=2$, speed $1$, $\gamma_5(a)=4$ and $M_5=2$. The predecessors modulo $5$ are $3$ and $1$, respectively, so their first digits are $6$ and $2$, giving $6248$ and $2486$. The block $8624$ does occur at height $1$ for $a=4$, but no admissible even tetration base can give it at $\start$.

\emph{Infinite families.} Each even witness retains its word modulo $2^{2\speedd}5^{\speedd+1}$. The first factor fixes the residue of $a$ modulo $4$ and $\min\{\nu_2(a),2\speedd\}$. The second fixes the residue of $a$ modulo $5$ (and hence $\ord_5(a)$), $\speedd$ and $\gamma_5(a)$. These data determine the starting height, the initial digit and the ratio.
\end{proof}

\section{Decimal classification}
\textbf{Theorem 5 (decimal classification).} For every integer $a>1$ with $10\nmid a$, the decimal shifts are periodic from $\start$. Their least repeating word from that height is one of the $21$ words of Table~\ref{tab:words}. All $21$ occur for odd $a$ and exactly $14$ occur for even $a$.

\begin{proof}
Proposition 4 settles the even bases. Suppose $a$ is odd and $5\mid a$. Then, $\speedd=\nu_2(a^2-1)-1$ and $\nu_2(D_b)=\nu_2(a-1)+b\speedd$. If $\start=1$, then $S_1=\speedd$ forces $\nu_5(a)=\speedd$. But $\nu_2(D_2)$ and $\nu_5(D_2)=a\speedd$ would both exceed $2\speedd$. For $b\ge2$ the increment of $\nu_5(D_b)$ is at least $a-1>\speedd$, since $2^{\speedd}\le a+1<2^{a-1}$. If $5$ attained the minimum at $\start$, its increment there would be at most $S_{\bar b}-S_{\bar b-1}=\speedd$. Thus, only $2$ attains the minimum, giving the word $5$.

Now suppose $\gcd(a,10)=1$. Theorem 2 gives periodicity from $\start$. If only $2$ attains the minimum, the word is again $5$. If only $5$ does, the first sixteen possibilities in Table~\ref{tab:words} follow from the four digits and four ratios of Section 5. If both do, their slopes agree. Both valuations are affine from $b=1$ since $4\mid D_b$ for $b\ge1$. Equality at $\start$ therefore gives $\nu_5(D_1)=\nu_2(D_1)=\nu_2(a-1)+\speedd$. By \eqref{lift}, $\ord_5(a)\mid a-1$ and $\nu_5(a-1)=\nu_2(a-1)>0$. Hence, $a\equiv1\pmod{5}$ and $\speedd=\nu_5(a-1)=\nu_2(a^2-1)-1\ge2$. Thus, $a=1+10^{\speedd}u$ with $\gcd(u,10)=1$. For $u$ in the classes $1,3,7,9$ modulo $10$, the construction in Theorem 3 gives respectively $9,3971,7931,19$ from height $2$ (cf.\ \cite{noel}). The witnesses below attain every listed possibility.
\end{proof}

\begin{table}[H]
\centering
\caption{Decimal words and witnesses $(a,\start)$}\label{tab:words}
\smallskip
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{.89\linewidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
Word & Ratio modulo $5$ & Even tetration base & Odd tetration base \\
\midrule
$2$ & $1$ & $(48,2)$ & $(9,1)$\\
$4$ & $1$ & $(36,2)$ & $(11,2)$\\
$6$ & $1$ & $(52,2)$ & $(83,2)$\\
$8$ & $1$ & $(2,3)$ & $(53,1)$\\
\addlinespace[2pt]
$28$ & $4$ & $(18,3)$ & $(33,1)$\\
$82$ & $4$ & $(88,2)$ & $(39,1)$\\
$46$ & $4$ & $(12,2)$ & $(3,2)$\\
$64$ & $4$ & $(16,2)$ & $(41,2)$\\
\addlinespace[2pt]
$2486$ & $2$ & $(72,2)$ & $(21,2)$\\
$6248$ & $2$ & $(4,2)$ & $(13,1)$\\
$4862$ & $2$ & $(28,2)$ & $(19,1)$\\
$8624$ & $2$ & --- & $(77,1)$\\
\addlinespace[2pt]
$4268$ & $3$ & $(6,3)$ & $(73,1)$\\
$8426$ & $3$ & $(32,2)$ & $(31,2)$\\
$6842$ & $3$ & $(8,2)$ & $(29,1)$\\
$2684$ & $3$ & --- & $(7,2)$\\
\midrule
$5$ & undefined & --- & $(5,4)$\\
$9$ & $1$ & --- & $(101,2)$\\
$3971$ & $3$ & --- & $(301,2)$\\
$7931$ & $2$ & --- & $(701,2)$\\
$19$ & $4$ & --- & $(901,2)$\\
\bottomrule
\end{tabular*}\par
\smallskip
\begin{minipage}{.89\linewidth}
\small The ratio is $s_{\bar b+1}(a)/\sfirst$ in $\mathbb F_5$, except for the word $5$, for which it is undefined. A dash indicates that no even tetration base realizes the corresponding word. The entries follow from Sections 2--5 (e.g., $S_b$ for $a=5$ begins $1,5,8,10,12$). For $b\ge1$ the valuations $(\nu_2(D_b),\nu_5(D_b))$ are $(1+3b,2(b-1))$ at $a=7$ and $(2+2b,b)$ at $a=77$.
\end{minipage}
\end{table}

\section{A modular reformulation of Conjecture 2}
\para{The 2020 conjecture.} Write $[N]_j$ for the decimal digit at position $j$ from the right, starting at zero. For an integer $a>1$ with $10\nmid a$, consider the two digits $[\tower b]_{S_b}$ and $[\tower{b+1}]_{S_b}$. Conjecture 2 of \cite[p.~252, (2)--(3)]{speed2020} asks whether their ordinary absolute difference is preserved when the height and the digit position are advanced together.

In the notation of this paper, take $b\ge a$ and $S_b>0$. For odd $a$ the proposed lag is $\ell=1$ with $b\ne1$, and for even $a$ it is $\ell=2$ with $b\ne2$. The proposed equality is
\[
 \big|[\tower b]_{S_b}-[\tower{b+1}]_{S_b}\big|
 =
 \big|[\tower{b+\ell}]_{S_b+\ell\speedd}
       -[\tower{b+\ell+1}]_{S_b+\ell\speedd}\big|.
\]
Both cases fail. Table~\ref{tab:fail} gives the heights, the positions and the digit pairs in that order. In these examples $\speedd=1$, so the positions on the right are also $S_{b+\ell}$.
\begin{table}[H]
\centering
\caption{Counterexamples to the absolute-difference law}\label{tab:fail}
\smallskip
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{ccccc}
\toprule
$a$ & Heights & Positions & Digit pairs & Absolute differences\\
\midrule
$3$ & $3\to4$ & $2\to3$ & $(9,3)\to(9,5)$ & $6\to4$\\
$4$ & $4\to6$ & $3\to5$ & $(2,8)\to(3,7)$ & $6\to4$\\
\bottomrule
\end{tabular}
\end{table}
In both rows the circular distance remains $4$. The distinction matters because a change of sign modulo $10$ leaves the circular distance unchanged.

\para{Corollary 6 (corrected two-step law).} Let $a>1$, $10\nmid a$, and let $L$ be the length of the APS. For every $b\ge\start$,
\[
 s_{b+2}(a)\equiv
 \begin{cases}
  s_b(a)\pmod{10} & \text{if }L\in\{1,2\}\\
  -s_b(a)\pmod{10} & \text{if }L=4
 \end{cases}.
\]
In particular the sign is fixed for the entire tail. The circular distance $\min\{s_b(a),10-s_b(a)\}$ between the two digits repeats after two steps.

\begin{proof}
In each four-letter word of Table~\ref{tab:words}, opposite digits sum to ten (as the first author observed in \cite[Sec.~3]{graham}). The shorter words repeat after two steps. Both signs give the same circular distance.
\end{proof}
For odd bases the lag cannot in general be reduced to one, even allowing either sign. For $a=7$ the word is $2684$. At heights $7$ and $8$ the shifts are $6$ and $8$, and $8\not\equiv\pm6\pmod{10}$.

\para{Modular digit differences beyond the stable suffix.} The first author already studied cycles involving up to four digits beyond the stable suffix in the decimal numeral system in his 2011 monograph \cite[pp.~49--59]{book} (see also \cite[p.~252, Remark 5]{speed2020}). As the stable suffix grows, how does the periodic behavior of the modular digit differences change as we move farther to its left?

Let $r>1$ be squarefree (i.e., $r=\operatorname{rad}(r)$) and let $[N]_j^{[r]}$ denote the digit of $N$ at position $j$ in radix $r$ (counting from zero on the right, with leading zeros). For $a>1$ such that $r\nmid a$ and integers $k\ge1$ and $b\ge\bar b(a)$, define $s_{b,k}^{[r]}(a)\in\{0,\ldots,r-1\}$ by
\[
 s_{b,k}^{[r]}(a)\equiv [\tower b]_{S_b+k-1}^{[r]}-[\tower{b+1}]_{S_b+k-1}^{[r]}\pmod{r}.
\]
In particular, $s_{b,1}^{[r]}(a)=\shift b$, whereas $s_{b,k}^{[r]}(a)$ may vanish for $k>1$.

For $k>1$, a borrow in a less significant column can affect the digit in the column under consideration. Hence, the modular difference of the two digits need not equal the corresponding digit of $D_b/r^{S_b}$ reduced modulo $r^k$. For example, in radix $10$, $\tower2=27$ and $\tower3=3^{27}\equiv987\pmod{1000}$ for $a=3$. Thus, $S_2=1$ and $s_{2,2}(3)\equiv0-9\equiv1\pmod{10}$, whereas the least nonnegative residue of $D_2/10$ modulo $100$ is $04$ (i.e., its tens digit is $0$).

For $k=1$, Theorems 2 and 3 give eventual periodicity for every admissible base and show that the least eventual periods range over all positive divisors of $\lambda(r)$. In particular, the minimum is $1$ and the maximum is $\lambda(r)$.

\para{Open problem.} Fix a squarefree radix $r>1$ and an integer $k\ge2$. Is the sequence $(s_{b,k}^{[r]}(a))_{b\ge\bar b(a)}$ eventually periodic for every integer $a>1$ such that $r\nmid a$?

As $a$ varies over the admissible bases for which the sequence is eventually periodic, are the least eventual periods bounded above by a function of $r$ and $k$ alone? If so, determine their maximum or give nontrivial lower and upper bounds for it. How does this maximum vary with $k$ for fixed $r$?

What is the smallest attainable least eventual period for each pair $(r,k)$? In particular, can one always choose $a$ so that $s_{b,k}^{[r]}(a)$ is eventually constant (possibly zero)?

\para{Two different issues in the OEIS data.} In the version consulted on 29 December 2026 \cite{oeis}, A376842 still listed $6248$ at $a=21$. Here $S_b=b+1$ for $b\ge1$ and the shifts begin $6,2,4,8,6$. With $S_0=0$ we obtain $\bar b(21)=2$ and $2486$ \cite{prior,singh}. A literal use of the initial difference in \cite[Def.~2.2]{graham} with $\tower0=1$ would give $S_0=\nu_{10}(20)=1$, $\bar b(21)=1$ and $6248$. The example $301$ in Section 1 helps distinguish these conventions.

A378419 orders distinct words by first appearance. In the version consulted on the same date, its entries $12$ and $13$ were $2486,4862$. Yet $4862$ first occurs at $19$, before $2486$ at $21$ here or at $23$ in the data for A376842. This order is independent of the choice at $21$.

\section{Further remarks and verification}
\para{Polynomial iteration.} The local multiplier argument extends to certain polynomial iterations, in which the derivative at the limit determines the multiplier. For squarefree $r$, let $x_{b+1}:=f(x_b)$ with $f\in\mathbb Z[X]$ and $x_0\in\mathbb Z$. Let $E_b:=x_b-x_{b+1}$ and suppose $E_b\ne0$ and $x_b\to\eta_p$ in $\mathbb Z_p$ with $f'(\eta_p)\ne0$ for every $p\mid r$. Define shifts by dividing $E_b$ by the highest power of $r$ dividing it and reducing modulo $r$. The quotient $E_{b+1}/E_b=(f(x_b)-f(x_{b+1}))/(x_b-x_{b+1})$ is a polynomial in the two arguments and tends to $f'(\eta_p)$. Its valuation and leading unit eventually equal those of the derivative. The eventual valuation of this quotient is strictly positive at each prime $p\mid r$, since otherwise the valuation of $E_b$ would eventually be constant, contradicting $E_b\to0$ in $\mathbb Z_p$. Thus, the valuations of $E_b$ are eventually affine with minimum slope $w:=\min_{p\mid r}\nu_p(f'(\eta_p))$. On primes eventually attaining the minimum, \eqref{crt} gives the multiplier $u_p(f'(\eta_p))(r/p)^{-w}$, and zero elsewhere. The shift period divides $\lambda(r)$, but this argument does not locate its start relative to constant speed.

\para{Computations.} \looseness=-1 The scripts in \texttt{checks/} accompany this article. Direct modular calculations agreed with the even-base formula for all $4\,000$ even $2\le a\le10\,000$ with $5\nmid a$. We tested \eqref{prediction} at $\start,\start+1,\start+2$ on the $785$ pairs with squarefree $2\le r\le30$, $2\le a\le50$, $r\nmid a$. For each $2\le r\le60$ and each divisor of $\lambda(r)$ we tested the construction for $t=2,3$ ($270$ radix--order pairs).

\para{Formal verification.} The project uses Lean 4.36.0. In \texttt{Decimal/}, \texttt{Decimal.APS} uses the first height of constant speed and \texttt{Decimal.Spells} requires repetition with minimal period on the entire tail. Thus \texttt{Decimal.even\_exact} and \texttt{Decimal.odd\_exact} classify the full cycles. We adapt lemmas from \cite{lts}, where the target tests membership of the compressed first four shifts. In \texttt{Phase/}, \texttt{Phase.squarefree\_law}, \texttt{Phase.spectrum}, \texttt{Phase.realize} and \texttt{Phase.first\_product} cover Theorems~2--3 and \eqref{test}. The project also covers block frequencies, entropy, polynomial iteration, Corollary~6 and both refutations in Section~7. The additional module \texttt{V5.lean} proves \eqref{eq:multiplicative-bound} and the period spectrum for $k=1$.

\para{Author contributions and declaration of AI assistance.} Marco Ripà initiated the study of phase shifts of integer tetration in 2011 and formulated the conjecture on the $21$ decimal cycles and its restriction to $14$ cycles for even tetration bases in 2024. Building on his earlier investigations, he developed the decimal argument with AI assistance, proposed the inclusion of the previously proved multiplicative inequality from Conjecture~3.1 of \cite{notation}, reformulated his 2020 conjecture in modular terms, and posed the open problem in Section~7 for arbitrary squarefree radices. Aldo Roberto Pessolano used AI tools to derive the results for squarefree radices, run numerical checks, formalize the proofs in Lean, and write and revise the paper. Both authors take full responsibility for the mathematical content of this work. \par

\end{document}